\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Spectral and Ramsey bounds for Berge cycles},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000081}\quad Berge cycles\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}

\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000081}{Proofs and People\enspace / \enspace P000081}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Spectral and Ramsey bounds for Berge cycles\par}\vspace{4pt}
Fix $r\ge3$. In linear $r$-uniform hypergraphs avoiding either Berge pentagons or loose pentagons, we find a transition in the maximum $p$-spectral radius at $p=2r/3$. The maximum stays bounded up to this point and is $n^{3/2-r/p+o(1)}$ above it.

A single fixed Gram matrix gives the examples. The same construction determines the power of the number of colours in the multicolour and list Ramsey problems for Berge pentagons. A separate construction from code locators gives an analogous result for squares.
\begin{center}
\begin{tikzpicture}

\coordinate (b) at (0,0);\coordinate (d) at (3.8,1);\coordinate(e) at (3.8,-1);
\draw[main] (b)--(1.7,1)--(d);\draw[main] (b)--(1.7,-1)--(e);
\draw[accent,fill=warm!10] (d)--(e)--(5.8,0)--cycle;
\foreach \v in {b,d,e}{\node[pt] at (\v){};}
\node[pt] at (1.7,1){};\node[pt] at (1.7,-1){};
\node[left] at (b){$b$};\node[above] at (d){$d$};\node[below] at (e){$e$};\node at (4.45,0){$g$};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}The two teal paths have two hyperedges each. If both endpoint pairs are heavy, one can choose the paths to avoid unintended intersections. The edge $g$ then closes a loose pentagon.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{One normalization, two competing examples}

For a linear hypergraph on $n$ vertices, compare a vector supported on a single edge with the uniform vector of unit $\ell_p$ norm. The first test gives a positive constant depending only on $r,p$. In a construction with $n^{3/2+o(1)}$ edges, the second gives $n^{3/2-r/p+o(1)}$. The two powers meet when $p=2r/3$. To show that this is the actual transition, one needs to exclude another possibility, a vector concentrating just enough mass on each of many different degree scales to gain a logarithmic factor at the endpoint.

There are two relevant notions of a cycle. In a Berge cycle only the specified consecutive incidences are required. A loose cycle has exactly the prescribed intersections. Every loose pentagon gives a Berge pentagon. Thus a bound proved under exclusion of loose pentagons covers both classes, while a lower construction should avoid even Berge pentagons. Results for the unweighted problem include work of Ergemlidze, Gy\H ori and Methuku~\cite{1705.03561}. The spectral question at $p=r$ is particularly natural in view of Dong, Duan and Wang~\cite{Dong}. We first explain why their proposed examples already lose to a known construction of Parvatov~\cite{2601.06374} in the range under consideration.

\why{The construction and its two uses.}
Fixing the norm in a sphere construction forbids a nontrivial midpoint. Fixing an entire Gram matrix permits a similar argument simultaneously for several classes of vertices. The resulting hypergraph need only exclude cycles using distinct edges. This is the reason one layer suffices here, while the homomorphism problem in~\cite[Section~4]{pnp-P000076} also has to control returns with repetitions. A code construction gives another source of examples for the square. We isolate the conversion of code locators into sets without bounded-coefficient relations, with the input from Yekhanin~\cite{2610.19960} stated where it is used.

Finally, the covering argument for multicolour Ramsey numbers in DeStefano, Mahon, Simutis and Tait~\cite{2109.13969} applies to these examples. Indexing independent copies by the available colours makes the list version follow at the same exponent. For an upper bound on the number of triples when \emph{every} Berge cycle through length five is excluded, see~\cite[Theorem~7.1]{pnp-P000083}.
\section{Spectral radii of linear hypergraphs without pentagons}
\label{sec:more-spectral}

The clique construction in~\cite[Sections~2 and~4]{pnp-P000076} has a simpler relative in spectral extremal theory.
Here a single layer of integer vectors with a fixed Gram matrix suffices.
The extra layers in the domination problem also control the number of
closed five-walks in the shadow, including walks with repeated hyperedges.

An $r$-graph is \emph{linear} if any two edges meet in at most one vertex.
A Berge pentagon consists of distinct vertices $v_1,\ldots,v_5$ and distinct
edges $e_1,\ldots,e_5$ with $v_i,v_{i+1}\in e_i$, cyclically.
In a linear hypergraph such a pentagon is \emph{loose} if nonconsecutive
edges are disjoint. Following
\href{https://doi.org/10.1016/j.laa.2020.04.004}{Zhou, Kang, Liu and Shan},
write
\[
 \lambda_p(H)=\max_{x\ge0,\,\sum_v x_v^p=1}
 r\sum_{e\in E(H)}\prod_{v\in e}x_v
 \qquad(1\le p<\infty).
\]
At $p=r$ this is the spectral radius $\rho(H)$ of the Cooper--Dutle
adjacency tensor. In particular $\rho(H)\ge r|E(H)|/|V(H)|$ by the
constant vector.

\subsection*{A negative answer to Problem 28}

\href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v33i3p82/pdf/\#page=21}{Dong, Duan and Wang, Problem 28}
ask whether a certain union of $r$-fans and a hyperstar, with their
centres identified, maximizes $\rho$ among linear $n$-vertex $r$-graphs
without a Berge pentagon for the specified uniformities and all sufficiently large
$n\equiv1\pmod{r-1}$. An $r$-fan consists of $r$ edges through a common
centre and one more edge meeting each of those edges away from the centre.

\begin{proposition}
The proposed graph has spectral radius at most $n^{1/r}+1$. For every
fixed $r\ge4$ it fails to maximize the spectral radius for every
sufficiently large admissible $n$.
\end{proposition}
\begin{proof}
Give the centre weight $z_u=n^{1/r}$ and each other vertex weight $1$.
At the centre,
\[
 z_u^{1-r}\sum_{e\ni u}\prod_{w\in e\setminus\{u\}} z_w
 \le n^{1/r}.
\]
At every other vertex the analogous expression is at most $n^{1/r}+1$,
since it lies in one edge through the centre and at most one other edge.
The maximum of these expressions bounds $\rho$ from above. Indeed, take
a nonnegative maximizing vector $x$ for $\lambda_r$, and use its
eigenvalue equation
$\rho x_v^{r-1}=\sum_{e\ni v}\prod_{w\in e\setminus\{v\}}x_w$
at a vertex maximizing $x_v/z_v$. The equation follows from Lagrange
multipliers since replacing a real vector by its absolute values can
only increase the objective.

Already \href{https://arxiv.org/abs/2601.06374}{Parvatov, Theorem 1}
gives linear hypergraphs of Berge girth at least six on $n$ vertices
with $n^{11/8-o(1)}$ edges. Their average degrees are at least
$n^{3/8-o(1)}$, which beats the proposed example. The result below
improves this comparison to $n^{1/2-o(1)}$ by allowing Berge squares.
\end{proof}

\section{The full range of spectral exponents}

\begin{theorem}\label{thm:more-pspec}
Fix $r\ge3$ and $1\le p<\infty$. For either choice of forbidden
pentagon, Berge or loose, the maximum of $\lambda_p(H)$ over the
linear $n$-vertex $r$-graphs avoiding that pentagon is
\[
 \begin{cases}
  \Theta_{r,p}(1) & 1\le p\le 2r/3,\\
  n^{3/2-r/p+o(1)} & p>2r/3.
 \end{cases}
\]
More precisely, if $H$ is linear with $m\ge1$ edges and no loose pentagon,
then for some constant $C_r$,
\[
 m\le C_r n^{3/2},\qquad
 \lambda_p(H)\le C_r m^{\max\{0,\,1-2r/(3p)\}}.
\]
For $p>2r/3$ the loss in the lower bound is at most
$\exp(O_r(\sqrt{\log n}))$.
\end{theorem}

At $p=r$ this gives the exponent $1/2$ for all uniformities. For the
Berge problem \href{https://doi.org/10.37236/12561}{Dong, Duan and Wang,
Theorem 27} give upper bounds with explicit constants.
The unweighted upper estimate for loose cycles is a case of the work of
\href{https://sites.miamioh.edu/jiangt/files/2021/12/linear-cycles-cpc.pdf}{Collier-Cartaino, Graber and Jiang}.
For triples, \href{https://arxiv.org/abs/1705.03561}{Ergemlidze,
Gy\H{o}ri and Methuku} give a sharp asymptotic for the unweighted Berge
problem. Our aim here is the weighted estimate and a matching power
for arbitrary fixed uniformity.

\begin{lemma}\label{lem:more-light}
Order the vertices of each edge of a linear $r$-graph $H$ arbitrarily.
Fix three positions and let $T$ consist of the triples in those
positions, one from each edge of $H$. If $H$ contains no loose pentagon,
then
\[
 \sum_{abc\in E(T)}y_a y_b y_c\le C_r
 \qquad\text{whenever } y\ge0,\quad \sum_v y_v^2=1 .
\]
\end{lemma}
\begin{proof}
A two-edge path from $b$ to $d$ in $H$ is a pair of distinct edges
containing $b,a$ and $a,d$ respectively for some $a\notin\{b,d\}$.
Its midpoint $a$ determines the edges by linearity.
Call $bd$ heavy if there are more than $D=20r^2$ such paths, and light
otherwise. Given a forbidden vertex $z$ distinct from the endpoints,
at most $2(r-1)$ paths contain $z$ in either edge. For example,
if $z$ belongs to the first edge, then $b,z$ determine that edge,
leaving at most $r-1$ choices for $a$.

For an edge $g$ and a vertex $b\notin g$, at most one $d\in g$
has $bd$ heavy. Otherwise take distinct such vertices $d,e$.
Choose a path from $b$ to $d$ avoiding all of $g\setminus\{d\}$.
Choose a path from $b$ to $e$ avoiding $g\setminus\{e\}$ and all
vertices of the first path except $b$. This is possible since fewer
than $3r$ vertices are forbidden at either step. The two paths and $g$
form a loose pentagon.

Put $L_a=\{\{b,c\}:abc\in E(T)\}$. By Cauchy--Schwarz,
\[
 \left(3\sum_{abc\in E(T)}y_a y_b y_c\right)^2
 \le \sum_a\left(\sum_{\{b,c\}\in L_a}y_by_c\right)^2.
\]
The diagonal terms sum to at most $1$ by linearity. For an ordered
pair of distinct link edges $\{b,c\},\{d,e\}$, the two original
hyperedges intersect only at $a$. By the preceding observation the
heavy pairs across $\{b,c\}$ and $\{d,e\}$ form a matching. Hence
there is a perfect matching of light pairs, say $bd,ce$. Bound
\[
 y_b y_c y_d y_e\le\tfrac12(y_b^2y_d^2+y_c^2y_e^2).
\]
Each ordered pair $(b,d)$ on the right is used at most $D$ times.
Indeed $a$ must be a midpoint of a path from $b$ to $d$ in $H$,
and once $a$ is specified both original edges and hence both projected
triples are fixed. Thus the cross terms sum to at most
$D(\sum_v y_v^2)^2$, as desired.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:more-pspec}]
Put $y_v=x_v^{p/2}$, $w_e=\prod_{v\in e}x_v$ and $\alpha=3p/(2r)$.
For each edge the geometric mean of $y_a y_b y_c$ over its triples is
$w_e^\alpha$. Bounding this by the arithmetic mean, summing over edges
and applying Lemma~\ref{lem:more-light} to each choice of positions gives
$\sum_e w_e^\alpha\le C_r$. The choice $x_v=n^{-1/p}$ gives
$m n^{-3/2}\le C_r$. If $\alpha\le1$, use $w_e\le1$.
Otherwise H\"older gives
$\sum_e w_e\le m^{1-1/\alpha} C_r^{1/\alpha}$.
\end{proof}

\section{A construction with one fixed Gram matrix}

\begin{proposition}\label{prop:more-gram}
For fixed $r\ge3$ and every sufficiently large $n$, there is an
$r$-partite linear $r$-graph on $n$ vertices with at least
$n^{3/2}\exp(-O_r(\sqrt{\log n}))$ edges and no Berge triangle or
Berge pentagon. Every Berge square has its four cycle vertices in
only two parts.
\end{proposition}
\begin{proof}
Choose a positive integer $d$ and put $M=2^d$.
Among all $3\times d$ matrices $A$ with entries in $\{1,\ldots,M\}$,
keep a largest family with the same $AA^\top$. There are at least
$M^{3d}/(dM^2+1)^6$ retained matrices, since each of the six entries
on and above the diagonal has at most $dM^2+1$ possible values.

For $i=1,\ldots,r$ write $k_i=(1,i,i^2)^\top$. The edge belonging to
$A$ has as its vertex in part $i$ the ordered pair of rows
\[
 (A_2-iA_1,\,A_3-i^2 A_1),
\]
where $A_j$ is row $j$ of $A$. Two matrices share this vertex
precisely when their difference is $k_i h^\top$ for some column $h$.
The vectors $k_i$ are pairwise nonproportional, so the hypergraph is
linear and distinct matrices give distinct edges. The number of
vertices is at most $r((r^2+2)M)^{2d}$. Choose the largest $d$ for
which this upper bound is at most $n$, and add isolated vertices.
Then $\log n=2d^2\log 2+O_r(d)$ and the claimed edge bound follows.

Suppose that a Berge cycle of length $s$ has successive edges
$A_0,A_1,\ldots,A_{s-1},A_s=A_0$. Write $u_i$ for the vector $k_j$
of the part where $A_{i-1}$ and $A_i$ meet. There are nonzero columns
$h_i$ with
\[
 A_i-A_{i-1}=u_i h_i^\top,\qquad
 \sum_{i=1}^s u_i h_i^\top=0.
\]
Consecutive parts differ, including at the cyclic join. Any three
distinct part vectors are independent by the Vandermonde determinant.
Thus if at most three parts occur, none can occur only once.
This excludes triangles, three-part squares and three-part pentagons.

The fixed Gram matrix gives a second identity. Put
$B_i=(A_i+A_{i-1})/2$. Subtracting the Gram matrices gives
$u_i(B_i h_i)^\top+(B_i h_i)u_i^\top=0$, so $B_i h_i=0$ since
$u_i\ne0$. Expand $\sum_i u_i\times(B_i h_i)=0$ using
$B_i=A_0+\sum_{j<i}u_j h_j^\top+u_i h_i^\top/2$.
The $A_0$ terms sum to zero by the closure identity, giving
\begin{equation}\label{eq:more-cross}
 \sum_{i<j}(u_i\times u_j)\langle h_i,h_j\rangle=0 .
\end{equation}

If exactly four parts occur and $s=4$ or $5$, one can name the
part vectors $U,V,W,Z$ so that $V,W,Z$ occur once each, in that
order. Rescale the four vectors to have sum zero, inversely rescaling
the $h_i$. This is possible since any three are independent.
Closure says that the three columns at $V,W,Z$ are identical, say
$h$. Taking the inner product of \eqref{eq:more-cross} with $U$ gives
\[
 0=\langle U,V\times W+V\times Z+W\times Z\rangle\|h\|^2
   =\det(U,V,W)\|h\|^2 .
\]
This contradicts $h\ne0$.

Finally suppose that all five parts are distinct.
In \eqref{eq:more-cross} the terms with $i=1$ sum to zero by closure,
as do the terms with $j=5$. Accounting for the common term gives
\[
 \sum_{2\le i<j\le4}(u_i\times u_j)\langle h_i,h_j\rangle
 =(u_1\times u_5)\langle h_1,h_5\rangle .
\]
Write $u_1=\sum_{i=2}^4 a_i u_i$ and $u_5=\sum_{i=2}^4 b_i u_i$.
All coefficients are nonzero, and the ratios $t_i=b_i/a_i$ are
pairwise distinct. Indeed, equality of two ratios would give a
dependence between $u_1,u_5$ and the remaining basis vector.
Closure gives $h_i=-a_i h_1-b_i h_5$ for $2\le i\le4$.
The three cross products on the left form a basis of $\mathbb R^3$.
Comparing coefficients and dividing by $a_i a_j$ yields
\[
 \|h_1\|^2+2t_i\langle h_1,h_5\rangle+t_i t_j\|h_5\|^2=0
 \qquad(2\le i<j\le4).
\]
Subtract the equations for $(2,3)$ and $(2,4)$. This gives
$t_2(t_3-t_4)\|h_5\|^2=0$, again impossible.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:more-pspec}]
A single edge yields $\lambda_p\ge r^{1-r/p}$.
For $p>2r/3$ take the construction in Proposition~\ref{prop:more-gram}
and use $x_v=n^{-1/p}$. This gives
$\lambda_p\ge n^{3/2-r/p}\exp(-O_r(\sqrt{\log n}))$ for both
forbidden families.
\end{proof}

\section{From code locators to simultaneous Sidon sets}
\label{sec:more-locators}

A construction of Sergey Yekhanin for nonlinear codes gives a short
way to recover a missing proof in additive combinatorics.
\href{https://arxiv.org/pdf/1310.5374\#page=2}{Cilleruelo and Timmons}
reported a lower bound for $k$-fold Sidon sets, attributing it to
Axenovich and to Verstra\"ete. The difficulty in recovering the argument
is described by
\href{https://arxiv.org/pdf/2508.03835\#page=33}{Fabian, Morris and Szab\'o,
Section 7.1}. In
\href{https://arxiv.org/pdf/2610.19960\#page=17}{Remark 5.3},
Yekhanin explains how the reported bound would give his distance-five
code. His own construction also supplies the implication in the
opposite direction.

\subsection*{Simultaneous avoidance}

Call a solution to $\sum_{i=1}^h c_i x_i=0$ \emph{trivial} if for
each value $x$ occurring in it we have $\sum_{i:x_i=x}c_i=0$.
A $k$-fold Sidon set avoids all nontrivial solutions with $h=4$,
$|c_i|\le k$ and $\sum_i c_i=0$.

\begin{theorem}\label{thm:more-locators}
Fix integers $k\ge1$ and $h\ge4$. For all sufficiently large $N$ there
is a set $A\subseteq [N]$ of size at least
\[
 N^{1/(h-2)}\exp\big(-O_{k,h}(\sqrt{\log N})\big)
\]
on which every solution of $\sum_{i=1}^h c_i x_i=0$ with integral
$|c_i|\le k$ is trivial. One may require this even modulo $N$, with
$0\notin A\pmod N$.
\end{theorem}

In particular, $k$-fold Sidon sets have size at least
$\sqrt N\exp(-O_k(\sqrt{\log N}))$. The constant-factor lower bound
$\Omega_k(\sqrt N)$ in the Lazebnik--Verstra\"ete conjecture remains
out of reach of this argument.

\begin{proof}
Take the alphabet size $q=hk+1$ and distance $d=h+1$ in
\href{https://arxiv.org/abs/2610.19960}{Yekhanin, \emph{Nonlinear
fixed-distance codes via real lifts of moment configurations}}.
We need the specific locators used to prove the code bound.
By Definition 3.1, the proof of Proposition 4.7 and Proposition 6.3
(Section 5 suffices for $h=4$), for every sufficiently large $n$
there are a prime $p$, an integer $m$ and a set
$S\subseteq\mathbb F_{p^m}$ of size $n$ such that
\[
 m=O_{k,h}(\sqrt{\log n}),\qquad
 m\log p\le\log n+O_{k,h}(\sqrt{\log n}).
\]
For any $s\le h$ distinct $z_1,\ldots,z_s\in S$ there are no
integers $0<|b_i|\le hk$ satisfying
\[
 \sum_i b_i=0\quad\text{in }\mathbb Z,\qquad
 \sum_i b_i z_i^j=0\quad\text{in }\mathbb F_{p^m}
 \quad(1\le j\le h-2).
\]

In an $\mathbb F_p$-basis, write
$(z,z^2,\ldots,z^{h-2})$ as $(h-2)m$ digits in
$\{0,\ldots,p-1\}$. Read these digits as an integer $a_z$
in base $B=hkp+1$. This map is injective. If
$\sum_{i=1}^h c_i a_{z_i}=0$ with $|c_i|\le k$, each signed digit
sum has absolute value at most $hk(p-1)<B$. Reducing modulo $B$,
dividing by $B$ and continuing gives zero in every digit. Thus if
$\sum_i c_i=0$, grouping equal locators and discarding groups of
coefficient sum zero gives a prohibited dependency unless the
solution was trivial.

The integers $a_z$ lie in $[0,B^{(h-2)m})$ and
\[
 B^{(h-2)m}\le n^{h-2}\exp\big(O_{k,h}(\sqrt{\log n})\big).
\]
Put $L=\lfloor N/(hk+1)^2\rfloor$. Taking
$n=\lfloor N^{1/(h-2)}\exp(-C\sqrt{\log N})\rfloor$ with
$C=C(k,h)$ large ensures that all $a_z<L$. Finally put
$A=\{hkL+a_z:z\in S\}$. Every signed sum of $h$ elements with
coefficients bounded by $k$ has absolute value less than $N$.
If it vanishes, the translation contributes $hkL\sum_i c_i$
and the original sum has absolute value less than $hkL$.
Thus $\sum_i c_i=0$, and the preceding argument applies.
\end{proof}

\subsection*{Berge girth five in every fixed uniformity}

\href{https://arxiv.org/pdf/2404.01839\#page=3}{Haymaker, Tait and Timmons}
identified a gap in a claimed construction for all uniformities
and obtained the desired exponent for $r\in\{4,5,6\}$.
The preceding theorem lets one use their general construction from
Section 2 with a single set of integer slopes.

\begin{corollary}\label{cor:more-girthfive}
For every fixed $r\ge3$ and all sufficiently large $N$ there is an
$r$-partite $r$-uniform hypergraph on $N$ vertices of Berge girth at
least five with at least
$N^{3/2}\exp(-O_r(\sqrt{\log N}))$ edges.
\end{corollary}

\begin{proof}
Set $M=\lfloor N/r\rfloor$ and $\lambda_i=2^{i-1}$ for $i\in[r]$.
Apply Theorem~\ref{thm:more-locators} modulo $M$ with
$h=4$ and $k=2^r$. On $[r]\times\mathbb Z/M\mathbb Z$ take the sets
\[
 E(x,a)=\{(i,x+\lambda_i a):i\in[r]\},
 \qquad x\in\mathbb Z/M\mathbb Z,\quad a\in A.
\]
Distinct parameters give distinct edges by comparing parts 1 and 2.
Suppose a Berge cycle of length $2\le\ell\le4$ passes in succession
through parts $i_1,\ldots,i_\ell$, with the edge of slope $a_j$
joining the vertices in parts $i_j$ and $i_{j+1}$, cyclically.
Adjacent part indices differ, and adjacent slopes differ since a
vertex and a slope determine the edge. Telescoping gives
\[
 \sum_{j=1}^\ell(\lambda_{i_{j+1}}-\lambda_{i_j})a_j=0
 \pmod M.
\]
Pad with zero coefficients if necessary. Triviality forces every
slope to occur at least twice. Hence $\ell=4$ and the slopes
alternate. We would then have
$\lambda_{i_1}+\lambda_{i_3}=\lambda_{i_2}+\lambda_{i_4}$ as
integers. Sums of two powers of two determine their unordered pair,
even with repetitions. This contradicts the adjacent part constraints.
There are $M|A|$ edges. Add isolated vertices to reach $N$.
\end{proof}

This resolves the exponent issue in the hypergraph construction.
Question 6.1 of Haymaker, Tait and Timmons allows arbitrary coefficients
in a prime field and is considerably stronger than what is needed here.

\subsection*{A quantitative consequence for graph bootstrap percolation}

Let $M_H(n)$ be the maximum number of parallel rounds until
stabilisation when each missing edge completing a copy of $H$ is added.
For instance, suppose $H$ is bipartite with part sizes $3\le r\le s$,
and that every vertex has degree at least half the size of the
opposite part plus one. Then
\[
 M_H(n)\ge n^{3/2}\exp\big(-O_H(\sqrt{\log n})\big).
\]
The same estimate applies under the hypotheses of
\href{https://arxiv.org/pdf/2508.03835\#page=40}{Fabian, Morris and
Szab\'o, Theorem 7.13}, which include this example by their Theorem 1.8
and its proof. This quantifies the $o(1)$ in their exponent.

Here are details of the substitution in their proof. Put $v=|V(H)|$
and take a prime $p$ between $n/(8v^2)$ and $n/(4v^2)$.
Our theorem with $N=p$, $k=8v$ and $h=4$ gives a
$(8v,4)$-fold solution-free set $A$ in their Definition 7.1.
Use their Construction 7.9 with shift $m=0$, as suggested after
Observation 7.10. Corollary 7.11 makes the closures of the chains
edge-disjoint. Lemma 7.12 applies since $A$ is also
$(8v,3)$-fold solution-free. Thus any nonmonochromatic four-cycle
in the union of the closures has four distinct dilation labels.
By Observation 7.10 its four edge differences give
\[
 \alpha_{11}a_{11}-\alpha_{12}a_{12}
 +\alpha_{22}a_{22}-\alpha_{21}a_{21}=0\pmod p,
 \qquad 1\le\alpha_{ij}\le4v-3.
\]
The four distinct labels make this impossible. As in their proof,
the Sidonian condition on each $H-e$ means that every nonmonochromatic
edge colouring of $H-e$ contains a nonmonochromatic four-cycle.
This verifies the required condition on the union of the chains.
Their Lemmas 5.5 and 4.6 now give at least
$\lfloor(p-1-2v)/(2v-2)\rfloor |A|$ rounds on at most
$2v^2(2p-2)\le n$ vertices, as claimed.

\section{A multicolour Ramsey consequence}

Let $R_r(\mathcal B(C_5),k)$ denote the least $n$ such that every
$k$-colouring of the $r$-subsets of an $n$-set contains a monochromatic
Berge pentagon.
\href{https://cs.nyu.edu/~zd2131/papers/22-berge-e-jc.pdf}{DeStefano,
Mahon, Simutis and Tait, Theorem 2} obtain order
$\Theta_r(k^{2/(2r-3)})$ for $3\le r<7$. They raise the issue of larger
uniformities in their conclusion. The construction above gives the
power for every fixed uniformity, with a subpolynomial loss.

\begin{corollary}
For fixed $r\ge3$ there are constants $A_r,B_r>0$ such that, for all
sufficiently large $k$,
\[
 k^{2/(2r-3)}\exp(-A_r\sqrt{\log k})\le R_r(\mathcal B(C_5),k)
 \le B_r k^{2/(2r-3)}.
\]
In the lower bound each colour class can be made linear and free of
Berge triangles as well.
\end{corollary}
\begin{proof}
By \href{https://doi.org/10.1017/S0963548311000691}{Gy\H{o}ri and Lemons},
every $n$-vertex $r$-graph without a Berge pentagon has $O_r(n^{3/2})$
edges, without assuming linearity. Comparing $\binom nr$ with the total
over all colours gives the upper bound.

For the lower bound, let $H$ be the $m$-edge construction of
Proposition~\ref{prop:more-gram} and put $N=\binom nr$.
Take $k$ independent uniformly random relabellings of $H$ on the same
vertex set. The expected number of uncovered $r$-sets is
$N(1-m/N)^k\le N\exp(-km/N)$, which is less than one for
$k\ge (N/m)(1+\log N)$. Choose a covering and give each $r$-set the
index of the first relabelling containing it. The number of colours
required is at most $n^{r-3/2}\exp(O_r(\sqrt{\log n}))$.
Taking $n=\lceil k^{2/(2r-3)}\exp(-A_r\sqrt{\log k})\rceil$
for sufficiently large $A_r$ proves the claim.
\end{proof}

\paragraph{Lists of colours.}
The same bounds hold if each $r$-set receives an arbitrary list of $k$ distinct allowed colours and we require the Ramsey conclusion for some assignment of lists. Identical lists give the upper bound. For the lower bound take one independent relabelling per colour appearing anywhere. Each $r$-set misses the relabellings indexed by its own list with probability $(1-m/N)^k$. The same expectation argument therefore produces an avoiding choice for every list assignment.

\paragraph{Berge squares.}
Both the ordinary and list Ramsey estimates also hold with $C_4$ in place of $C_5$. In the lower bound use the girth-five construction of Corollary~\ref{cor:more-girthfive}, so each colour class can be taken to have girth at least five. For the upper bound use the $O_r(n^{3/2})$ bound for Berge squares, as in the proof of Theorem 2 of DeStefano et al.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{5pt}
\bibitem{1310.5374} Javier Cilleruelo, Craig Timmons, \emph{k-fold Sidon sets}. \arx{1310.5374} (2013).
\bibitem{2109.13969} Zachary DeStefano, Hannah Mahon, Frank Simutis, Michael Tait, \emph{Multicolor Ramsey numbers for Berge cycles}. \arx{2109.13969} (2021).
\bibitem{Dong} B. Dong, C. Duan and L. Wang, \href{https://doi.org/10.37236/12561}{\emph{Bounds on the spectral radii of Berge $C_5$-free linear $r$-graphs}}. Electron. J. Combin. \textbf{33} (2026), \#P3.82.
\bibitem{1705.03561} Beka Ergemlidze, Ervin Győri, Abhishek Methuku, \emph{Asymptotics for Turán numbers of cycles in 3-uniform linear hypergraphs}. \arx{1705.03561} (2017).
\bibitem{2508.03835} David Fabian, Patrick Morris, Tibor Szabó, \emph{Slow graph bootstrap percolation III: Chain constructions}. \arx{2508.03835} (2025).
\bibitem{2404.01839} Kathryn Haymaker, Michael Tait, Craig Timmons, \emph{Hypergraphs of girth 5 and 6 and coding theory}. \arx{2404.01839} (2024).
\bibitem{2601.06374} Nikolai Parvatov, \emph{Uniform hypergraphs of girth $6$ and $8$ from generalized polygons}. \arx{2601.06374} (2026).
\bibitem{2610.19960} Sergey Yekhanin, \emph{Nonlinear fixed-distance codes via real lifts of moment configurations}. \arx{2610.19960} (2026).
\bibitem{pnp-P000076} \projectref{P000076}{Odd cycles, cliques and domination exponents}{Jonathan Noel is listed as a team member. }
\bibitem{pnp-P000083} \projectref{P000083}{Sparse pentagons and hypergraphs of girth six}{}
\end{thebibliography}
\end{document}